\documentclass[11pt,a4paper,twoside]{article}
\usepackage[width=153mm,top=28mm,bottom=28mm,headheight=15pt,headsep=7.5mm,footskip=12mm,centering]{geometry}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
  \input{glyphtounicode}
\fi
\usepackage{amsmath,amssymb,needspace,fancyhdr}
\usepackage[unicode,hidelinks,bookmarksnumbered,bookmarksopen,bookmarksopenlevel=1]{hyperref}
\hypersetup{pdftitle={First-prime uniqueness in the Selberg class},pdfauthor={Bodi Shaibat},
 pdfsubject={Number theory. Proposed proof. Revision 4.1},
 pdfkeywords={Selberg class, strong multiplicity one, Euler products, boundary values}}
\allowdisplaybreaks[1]

\newcommand{\pub}[2]{\href{https://doi.org/#1}{#2}}
\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{0pt}{-3ex plus -.7ex minus -.2ex}{1.35ex plus .25ex}{\normalfont\large\bfseries\raggedright}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{0pt}{-2.7ex plus -.7ex minus -.2ex}{1ex plus .2ex}{\normalfont\normalsize\bfseries\raggedright}}
\renewcommand{\@seccntformat}[1]{\csname the#1\endcsname.\enspace}
\renewcommand{\l@section}[2]{\@dottedtocline{1}{0pt}{1.75em}{#1}{#2}}
\renewcommand{\tableofcontents}{\par\medskip\centerline{\normalsize\bfseries Contents}\smallskip\begingroup\small\@starttoc{toc}\endgroup}
\def\@begintheorem#1#2{\trivlist\item[\hskip\labelsep\bfseries #1\ #2.]\normalfont\ignorespaces}
\def\@opargbegintheorem#1#2#3{\trivlist\item[\hskip\labelsep\bfseries #1\ #2\ \normalfont(#3).]\normalfont\ignorespaces}
\makeatother
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\qedsymbol}{\ensuremath{\square}}
\newcommand{\qed}{\unskip\nobreak\hfill\penalty50\hskip.4em\hbox{\qedsymbol}}
\newenvironment{proof}[1][Proof]{\par\addvspace{.48\baselineskip}\Needspace{2.9\baselineskip}\noindent\textit{#1.}\enspace\ignorespaces}{\ifhmode\qed\else\nobreak\noindent\hfill\qedsymbol\fi\par\addvspace{.55\baselineskip}}
\renewenvironment{abstract}{\begin{list}{}{\setlength{\leftmargin}{1.6em}\setlength{\rightmargin}{1.6em}\setlength{\parsep}{0pt}}\item\relax\small\textbf{Abstract.}\enspace\ignorespaces}{\end{list}}
\newcommand{\Scl}{\mathcal S}
\newcommand{\avg}[1]{\left\langle #1\right\rangle_T}
\newcommand{\Var}{\operatorname{Var}}
\begin{document}
\thispagestyle{plain}
\pdfbookmark[0]{First-prime uniqueness in the Selberg class}{opening}
\begin{center}
{\LARGE\bfseries First-prime uniqueness\\[3pt]in the Selberg class\par}
\vspace{12pt}
{\large Bodi Shaibat\par}
\vspace{5pt}
{\small\itshape Preprint, revision 4.1\quad $\cdot$\quad 17 December 2026\par}
\end{center}

\begin{abstract}
For two functions $F,G$ in the Selberg class, let $L_j$ be the sum of
$|a_F(p)-a_G(p)|/\sqrt p$ over the primes $e^j\le p<e^{j+1}$.
We present a proof candidate that the condition
$\sum_{J\le j\le CJ}L_j^2\to0$ for each fixed $C>1$ implies $F=G$.
In particular, the criterion includes agreement at all but finitely many primes.
The argument approximates the boundary argument of the Euler logarithm of $F/G$
in long-interval mean, and then uses the discrete phase constraint from the
functional equation. The approximation at prime squares uses the spacing of
integer roots in logarithmic frequency cells. The hypotheses include neither
polynomial local Euler factors nor an additional prime-square or zero-distribution estimate.
\end{abstract}
\tableofcontents
\section{Introduction and statement}
The Selberg class, introduced by Selberg \cite{Selberg}, is an axiomatic
framework for Dirichlet series with functional equations and Euler products;
see the surveys \cite{KPSurvey,Perelli}. Its strong multiplicity-one problem
asks whether two members with identical first-prime coefficients outside
finitely many primes must coincide. Murty and Murty \cite{Murty} studied
uniqueness using additional local Euler data. Kaczorowski and Perelli
\cite{KP} established the assertion for polynomial Euler products. Soundararajan \cite{Sound} showed that agreement
outside a set of primes of counting function $O(x^{1/2-\delta})$, with
$\delta>0$, implies equality of degrees, and obtained equality of the
functions under a further bound on prime-square coefficients. Farmer
\cite[Theorem 1.1]{Farmer} relaxed that additional bound and also gave an
alternative criterion involving the symmetric difference of critical-line
zero multisets. See also \cite{FPRS} for multiplicity-one results in a
framework with additional local Euler-factor structure.

The argument below is proposed to remove the extra prime-square or
zero-distribution hypothesis under the same thin-exceptional-set condition,
and to permit small nonzero discrepancies at first primes. A seminar
announcement by Ki \cite{Ki} in 2015 also reports a proof of strong
multiplicity one. The relationship to that announcement has not been
resolved. We make no claim of historical priority.

\vfill
\noindent\begin{minipage}{\linewidth}
\footnotesize
\emph{2020 Mathematics Subject Classification.} Primary 11M41. Secondary 11M26.\par
\smallskip
\emph{Preparation and status.} Bodi Shaibat directed the research. OpenAI Codex
and ChatGPT contributed substantially to the mathematical arguments, internal
checks and manuscript preparation. The author has not independently reconstructed
the full proof. The proposed proof has received neither independent specialist review nor formal verification.
\end{minipage}
\clearpage
\begin{theorem}[Proof candidate]\label{main}
Let $F,G\in\Scl$ and, for integers $j\ge0$, set
\[
 L_j=\sum_{e^j\le p<e^{j+1}}\frac{|a_F(p)-a_G(p)|}{\sqrt p}.
\]
If, for every fixed $C>1$,
\begin{equation}\label{condition}
 \lim_{J\to\infty}\sum_{J\le j\le CJ}L_j^2=0,
\end{equation}
where $J$ runs through positive integers, then $F=G$.
\end{theorem}
\begin{corollary}\label{cor}
If $a_F(p)=a_G(p)$ for all but finitely many primes, then $F=G$. More generally, either of the conditions
\begin{align*}
 \#\{p\le x:a_F(p)\ne a_G(p)\}&=O(x^{1/2-\delta})\quad(\delta>0),\\
 \sum_{p\le x}|a_F(p)-a_G(p)|&=o\bigl(\sqrt{x/\log x}\bigr)
\end{align*}
is sufficient.
\end{corollary}
\begin{proof}[Deduction from Theorem \ref{main}]
The first quantitative hypothesis and Ramanujan with $0<\epsilon<\delta$ give $L_j\ll e^{-(\delta-\epsilon)j}$. The second gives $L_j=o(j^{-1/2})$. Both imply \eqref{condition}. A finite exceptional set is covered by the first condition.
\end{proof}

\section{The Euler logarithm and its boundary phase}
Recall that $F\in\Scl$ has an absolutely convergent Dirichlet series $F(s)=\sum_{n\ge1}a_F(n)n^{-s}$ for $\Re s>1$, with $a_F(1)=1$ and $a_F(n)\ll_\epsilon n^\epsilon$ for each $\epsilon>0$. There is an integer $m_F\ge0$ such that $(s-1)^{m_F}F(s)$ is entire of finite order. Its completion satisfies
\[
 \Lambda_F(s)=Q_F^s F(s)\prod_\nu\Gamma(\lambda_\nu s+\mu_\nu)
 =\omega_F\overline{\Lambda_F(1-\bar s)},
\]
where $Q_F,\lambda_\nu>0$, $\Re\mu_\nu\ge0$, and $|\omega_F|=1$. Finally, for $\Re s$ sufficiently large, the Euler logarithm on the branch normalized to tend to zero as $\Re s\to+\infty$ is a Dirichlet series supported on prime powers with coefficients $O(n^{\theta_F})$ for some $\theta_F<1/2$. We absorb the factor $1/k$ in the coefficient of $p^k$ if using the convention $\log F(s)=\sum_{p,k}b_F(p^k)p^{-ks}/k$.

Set $H=F/G$ and write, on the normalized Euler branch,
\[
 \ell(s)=\log H(s)=\sum_{n\ge2}c(n)n^{-s},\qquad d_n=c(n)n^{-1/2}.
\]
Here $c(p)=a_F(p)-a_G(p)$. At every fixed $k\ge1$ we have
\begin{equation}\label{fixedpower}
 c(p^k)\ll_{k,\eta}p^\eta\qquad(\eta>0).
\end{equation}
Indeed the coefficient of degree $k$ in the formal logarithm of the local Dirichlet series is a polynomial in the first $k$ local coefficients, of weighted degree $k$. Apply Ramanujan with an exponent smaller than $\eta/k$. Exponentiation of the absolutely convergent Euler series and uniqueness of Dirichlet coefficients justify this local calculation. We use one common strict exponent $\theta<1/2$ for the Euler logarithms of $F$ and $G$.

\begin{lemma}\label{coeff}
Under \eqref{condition}, $\ell$ converges absolutely in $\Re s>1/2$, and
\begin{equation}\label{summability}
 \sum_p\sum_{k\ge3}|d_{p^k}|<\infty,\qquad
 \sum_{n\ge2}(1+\log n)^2|d_n|^2<\infty,\qquad
 \sum_{k\ge1}|d_{p^k}|<\infty\quad\text{for each fixed }p.
\end{equation}
In particular $H=\exp\ell$ on that half-plane.
\end{lemma}
\begin{proof}
The sequence $L_j$ is bounded, by taking $J=j$ and $C=2$ in \eqref{condition}. For $\Re s=1/2+\epsilon$, summation of $e^{-\epsilon j}L_j$ controls the first powers. For squares use \eqref{fixedpower} with $\eta<2\epsilon$. For the powers $k\ge3$, choose an integer $k_0$ with $k_0(1/2-\theta)>1$; the geometric tail for $k\ge k_0$ is summable over primes at the boundary. The finitely many lower powers $3\le k<k_0$ are summable by \eqref{fixedpower}. For the weighted square sum, Ramanujan gives
$\sup_{e^j\le p<e^{j+1}}|d_p|\ll e^{-j/4}$. Hence the first-prime
contribution in block $j$ is $O((j+1)^2e^{-j/4}L_j)$. The square contribution
converges even after multiplication by $(1+2\log p)^2$, since
$d_{p^2}\ll_\eta p^{-1+\eta}$ for every $\eta>0$. For higher powers use
$\sum |d_{p^k}|<\infty$ and
$\sup_{n\ge2}(1+\log n)^2|d_n|<\infty$, which follows from the strict Euler
exponent. For a fixed prime, the strict exponent gives geometric convergence of the local series. The identity for $H$ now follows by meromorphic uniqueness from $\Re s>1$.
\end{proof}

Let $\gamma(s)$ denote the quotient of the completing factors of $F$ and $G$, including their exponential factors, and let $w=\omega_F/\omega_G$. All gamma arguments have positive real part there, so $\gamma$ is a holomorphic unit on $\Re s>0$ and admits a holomorphic logarithm on that half-plane. For real $t$ off the divisor of $H$ on $\Re s=1/2$, put
\[
 u(t)=\lim_{\epsilon\downarrow0}\Im\ell(1/2+\epsilon+it),\qquad
 v(t)=\Im\log\gamma(1/2+it).
\]
Local continuation gives the first limit. The functional equation of the completed quotient gives
\begin{equation}\label{phase}
 u(t)+v(t)\in\tfrac12\arg w+\pi\mathbb Z.
\end{equation}
The sum is constant on intervals free of divisor points. At a divisor of signed order $m$ it has jump $m\pi$, obtained from $m\log(s-\rho)$ approached from the right. We use right limits at jumps. Stirling's formula gives $v'(t)=O(\log(2+|t|))$ and $v''(t)=O(1/|t|)$ for large $|t|$.

\begin{lemma}\label{var}
For $T\ge2$,
\begin{equation}\label{branch}
 \sup_{0<\epsilon\le1}|\Im\ell(1/2+\epsilon+it)|
 \ll\log(2+|t|),\qquad
 \Var_{[-3T,3T]}u\ll T\log T.
\end{equation}
\end{lemma}
\begin{proof}
Choose a common pole-clearing exponent $m$ and put $U(s)=(s-1)^mF(s)$, $V(s)=(s-1)^mG(s)$. Both are entire and polynomially bounded on every fixed vertical strip. This follows from absolute convergence on a far right line, the functional equation and Stirling on a far left line, and finite-order Phragm\'en--Lindel\"of on the intervening strip after division by a sufficiently large power of $s+c$, with $-c$ outside the strip. The exponential factors of the paired gamma products cancel in modulus, leaving polynomial growth on the left.

Fix $b>2$ sufficiently far right that $|U(b+it)|$ and $|V(b+it)|$ are bounded below uniformly in real $t$. For an entire function $D$ write $D^\#(z)=\overline{D(\bar z)}$. Form the entire functions
\begin{align*}
 W_t(z)&=U(z+it)V^\#(z-it),\\
 R_t(z)&=\tfrac12\bigl(e^{-i\alpha_t}W_t(z)+e^{i\alpha_t}W_t^\#(z)\bigr),
 \qquad \alpha_t=\arg W_t(b).
\end{align*}
At $z=b$, $R_t(b)=|W_t(b)|$ is bounded below. On $|z-b|\le b+2$ the maximum modulus is polynomially bounded in $2+|t|$. Jensen's formula therefore bounds its number of zeros, with multiplicity, in $|z-b|\le b+1$ by $O(\log(2+|t|))$.

On the real segment $1/2<x\le b$, we have
\[
 R_t(x)=|V(x+it)|^2\Re\bigl(e^{-i\alpha_t}H(x+it)\bigr).
\]
This identity extends through common zeros by continuity, since Lemma \ref{coeff} gives a holomorphic unit $H$ on the entire segment. Between successive zeros of $R_t$ a continuous argument of $H$ stays in an interval of length $\pi$. Its initial value $\Im\ell(b+it)$ is bounded by absolute convergence. Continuity through the zeros of $R_t$ bounds the difference between the argument at any point of the segment and its initial value by $\pi$ times the number of zeros plus a constant. This proves the first assertion of \eqref{branch}; it bounds the imaginary part only, not the full logarithm near a boundary divisor.

Jensen applied directly to $U(z+it)$ and $V(z+it)$ in the same disks (centered at $b$) bounds the total multiplicity on each unit segment of the central line by $O(\log(2+|t|))$. Formula \eqref{phase} expresses $u$ as a step function minus $v$. The sum of absolute jumps over $[-3T,3T]$ and the integral of $|v'|$ there are both $O(T\log T)$, proving the variation estimate.
\end{proof}

\section{Approximation by finitely many prime powers}
Choose a real, even Schwartz function $K$ with integral one and smooth Fourier transform $\widehat K(\xi)=\int_{\mathbb R}K(x)e^{-ix\xi}\,dx$ supported in $[-1,1]$. Fix $A\ge1$, let $R=A\log T$ and set $K_R(x)=RK(Rx)$. Convolving the absolutely convergent Euler series at $1/2+\epsilon$ and then sending $\epsilon\downarrow0$, using Lemma \ref{var} and dominated convergence at fixed $T,A$, gives
\begin{equation}\label{convolution}
 (K_R*u)(t)=\Im\sum_{n\le T^A}d_n\widehat K(\log n/R)e^{-it\log n}.
\end{equation}
Here and below $\avg{f}=T^{-1}\int_T^{2T}f(t)\,dt$. For every fixed real $b'$,
\begin{equation}\label{smooth}
 \avg{|u(t+b')-(K_R*u)(t+b')|}\le C_K/A+o(1).
\end{equation}
In fact, for $|x|\le T/2$, both arguments of the translation difference
lie in $[-3T,3T]$ for large $T$. Writing the difference as an integral against
the distributional derivative $du$ and using Fubini, its absolute integral
on $[T,2T]+b'$ is bounded by $|x|\Var_{[-3T,3T]}u$. The first absolute moment of $K_R$ is $O_K(1/R)$. For $|x|>T/2$, the logarithmic bound in \eqref{branch} and rapid decay of $K$ make the normalized integral $o(1)$. The constant $C_K$ is independent of $A$.

We use an elementary frequency-cell estimate (compare the separated-frequency
mean-value estimates of Montgomery and Vaughan \cite{MV}). For a finite exponential sum, partition the frequencies into $I_j=[j/T,(j+1)/T)$ and put $M_j=\sum_{\lambda\in I_j}|z_\lambda|$. Then
\begin{equation}\label{cell}
 \avg{\left|\sum_\lambda z_\lambda e^{-it\lambda}\right|^2}\ll\sum_j M_j^2.
\end{equation}
To prove it, majorize $1_{[1,2]}$ by a nonnegative smooth function of compact support in the variable $t/T$. Its Fourier decay bounds the contribution from cells $j,l$ by $O((1+|j-l|)^{-2})M_jM_l$. Sum using $2M_jM_l\le M_j^2+M_l^2$. The same bound holds on a fixed translated averaging interval, by absorbing the translation into the coefficients.

Fix an integer $N\ge2$ (independent of $T$ and $A$). The part of \eqref{convolution} with $N<n\le\sqrt T$ has mean square $O(\sum_{n>N}|d_n|^2)$, uniformly in $A$, since the logarithms of those integers are separated by more than $1/T$. For the larger indices, distinguish the three types of prime powers.

\emph{First powers.} Split frequency cells at integer log boundaries. This costs at most a factor two in the sum of squared masses. The sum of the squared subcell masses within the unit block $[j,j+1)$ is at most a constant times $L_j^2$. Thus the relevant sum from $\lfloor(\log T)/2\rfloor$ to $\lceil A\log T\rceil$ is $o(1)$ by \eqref{condition} with fixed $C>2A$.

\emph{Squares.} For $p>T^{1/4}$ the roots $p$ whose $2\log p$ lie in a cell form a subset of an interval with ratio at most $e^{1/(2T)}$. Counting integers yields
\[
 \sum_{p\text{ in cell}}p^{-1}\ll T^{-1/4}+T^{-1}.
\]
In more detail, if the smallest root in the cell is $P$, all the roots
lie in $[P,Pe^{1/(2T)}]$. There are $O(1+P/T)$ integers in this interval;
dividing by $P$ gives the stated reciprocal sum. Thus, writing
$M_I=\sum_{2\log p\in I,\,T^{1/4}<p\le T^{A/2}}
|c(p^2)\widehat K(2\log p/R)|/p$, we have
\[
 M_I^2\le \|\widehat K\|_\infty^2
 \left(\sum_{p\text{ in cell}}\frac1p\right)
 \left(\sum_{p\text{ in cell}}\frac{|c(p^2)|^2}{p}\right),
\]
where both sums are restricted to the indicated roots.
Summing over the disjoint cells and applying \eqref{fixedpower} gives
\begin{align*}
 C_K(T^{-1/4}+T^{-1})\sum_{p\le T^{A/2}}\frac{|c(p^2)|^2}{p}
 &\ll_{A,\eta,K}T^{-1/4+A\eta}=o(1),
\end{align*}
where $0<\eta<1/(4A)$; here $\sum_{p\le X}p^{-1+2\eta}\ll_\eta X^{2\eta}$ follows even by summing over all integers. In this estimate $A$ is fixed before choosing $\eta$.

\emph{Higher powers.} The absolute tail for $n>\sqrt T$ tends to zero by \eqref{summability}.

Write
\[
 P_N(t)=\Im\sum_{2\le n\le N}d_ne^{-it\log n}.
\]
The multiplier in \eqref{convolution} tends to one for each fixed $n$. Combining \eqref{smooth} with \eqref{cell}, the preceding estimates and Cauchy--Schwarz, first let $T\to\infty$ with $A,N$ fixed, then let $A\to\infty$. We obtain
\begin{equation}\label{approx}
 \limsup_{T\to\infty}\avg{|u(t+b')-P_N(t+b')|}
 \ll\left(\sum_{n>N}|d_n|^2\right)^{1/2}
\end{equation}
for each fixed translate $b'$, with the surviving constant independent of $N$. In particular this argument does not require pointwise convergence of the unsmoothed Euler series on the central line.

\section{Rigidity of the boundary phase}
The next argument needs only the distinctness of the frequencies $\log n$,
not the independence of the prime phases. For a fixed $h>0$, define
\[
 D_h f(t)=f(t+2h)-2f(t+h)+f(t),\qquad
 w_n(h)=(e^{-ih\log n}-1)^2.
\]
By \eqref{phase} and the estimate on $v''$,
\begin{equation}\label{lattice}
 \operatorname{dist}(D_hu(t),\pi\mathbb Z)
 \le |D_hv(t)|\ll_h T^{-1}
 \quad(T\le t\le 2T)
\end{equation}
almost everywhere. We use the elementary inequality, for real $x$,
\begin{equation}\label{elementary}
 \pi|x|\le x^2+\pi\operatorname{dist}(x,\pi\mathbb Z).
\end{equation}
For $|x|\ge\pi$ this is immediate; for $0\le y=|x|\le\pi$,
$y(\pi-y)\le\pi\min(y,\pi-y)$ proves it.

Put $X_N=D_hP_N$. From \eqref{approx} and \eqref{lattice},
\begin{equation}\label{latticeapprox}
 \lim_{N\to\infty}\limsup_{T\to\infty}
 \avg{\operatorname{dist}(X_N(t),\pi\mathbb Z)}=0.
\end{equation}
For any fixed $n\ge2$ and $N\ge n$, elementary orthogonality of distinct
positive real frequencies gives
\begin{align*}
 \lim_{T\to\infty}\avg{X_N(t)e^{it\log n}}
     &=\frac{d_nw_n(h)}{2i},\\
 \lim_{T\to\infty}\avg{X_N(t)^2}
     &=\frac12\sum_{2\le m\le N}|d_m|^2|w_m(h)|^2.
\end{align*}
Indeed each nonconstant exponential has mean tending to zero, and there
are only finitely many terms at each fixed $N$. The modulus of the first
mean is bounded by the mean of $|X_N|$. Applying \eqref{elementary}, taking
$T\to\infty$, then $N\to\infty$ using \eqref{latticeapprox}, we obtain
\begin{equation}\label{increment}
 \pi|d_n||e^{-ih\log n}-1|^2
 \le\sum_{m\ge2}|d_m|^2|e^{-ih\log m}-1|^4.
\end{equation}
Divide by $h^2$. Each summand on the right tends to zero as $h\downarrow0$
and is bounded by $4(\log m)^2|d_m|^2$, since
$|e^{-ix}-1|\le\min(2,|x|)$. Equation \eqref{summability} gives a summable majorant.
Dominated convergence in \eqref{increment} therefore yields
$\pi|d_n|(\log n)^2=0$. Since $n\ge2$ was arbitrary, every logarithmic
coefficient vanishes. The quotient $F/G$ is identically one on the
half-plane of absolute convergence and hence meromorphically everywhere.
This completes the proof of Theorem~\ref{main}.\qed

\section{An alternative final step}
For completeness, the same boundary approximation also admits a proof
using only unweighted square summability and absolute convergence on
individual prime circles, both included in Lemma~\ref{coeff}.
Choose $h>0$ such that $h\log p/(2\pi)$ is irrational for every prime $p$.
By \eqref{lattice}, \eqref{approx} and
$|e^{2ix}-e^{2iy}|\le 2|x-y|$, one has
\[
 \lim_{N\to\infty}\lim_{T\to\infty}\avg{e^{2i D_hP_N(t)}}=1.
\]
For fixed $N$, the vector $(p^{-it})_{p\le N}$ is equidistributed on its
finite product of circles: each nonconstant Laurent monomial has a
nonzero frequency by unique factorization of integers, and Laurent
polynomials are uniformly dense in continuous functions on that torus.
Thus the inner limit is
\[
 \prod_{p\le N}\int_{\mathbb T}
 \exp\!\left(2i\Im\sum_{p^k\le N}d_{p^k}w_{p^k}(h)z^k\right)dm(z),
\]
where $m$ is Haar probability measure on the unit circle. Every factor
has modulus at most one. For any fixed prime, its modulus must tend to
one as $N\to\infty$. The local sum converges uniformly by
\eqref{summability}. Equality in the triangle inequality then forces the
continuous exponential of its imaginary part to be constant. By
connectedness, that imaginary part is itself constant (not merely
constant modulo $\pi$). Taking Fourier coefficients of positive index
shows $d_{p^k}w_{p^k}(h)=0$ for all $k\ge1$. The choice of $h$ makes
$w_{p^k}(h)\ne0$. Repeating for each prime gives the conclusion.

\clearpage
\phantomsection
\end{document}